\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=0.94in,vmargin=0.80in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\pdftrailerid{}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newcommand{\fall}[2]{#1^{\underline{#2}}}
\newcommand{\archive}{Boole's Count of Arbitrary Constants in Factorial Series Is False.zip}
\title[Boole's count of arbitrary constants in factorial series is false]{Boole's Count of Arbitrary Constants\\ in Factorial Series Is False}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{31 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25818362}{10.5281/zenodo.25818362}}
\IfFileExists{\archive}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archive} >>} file {\archive}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archive) /UF (\archive) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archive) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The proof archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The proof archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
The memoir for which George Boole received a Royal Medal in 1844 contains a false rule. Boole asserted that every root of the leading coefficient in his factorial recurrence supplies an arbitrary constant. The assertion can fail when roots differ by an integer, and his own example loses a constant for every positive even value of its parameter $a$ when $q\neq0$. The correct number is $N-\operatorname{rank}C$, where $N$ counts the distinct nonnegative integral roots and $C$ is a strictly lower triangular matrix read from the recurrence. Boole treated the exception for differential equations in 1844, in 1859 and in a manuscript published in 1865. In 1860 he repeated the unqualified rule for difference equations, now with an explicit count, which passed into a German translation and three later English editions. His second method uses two exponential factors. For positive even $a$ the resulting series from the later root give proportional solutions. Two errors in the displayed formula for odd $a$ persisted through the 1958 edition. We also correct two formulas in the memoir. The angular integral on p.~275 lacks a power of $t$, and a sign on p.~278 produces a nonzero residual at an integer where the series terminates.
\end{abstract}
\maketitle

\section{One recurrence, two rules}
In his \emph{Treatise on Differential Equations} of 1859, George Boole derived the recurrence
\begin{equation}\label{rec}
 m(m-a)u_m-q^2u_{m-2}=0
\end{equation}
(with $n$ for our $q$) and read from it two series with two arbitrary constants. On the following page he stated the exception: when two roots of the leading coefficient differ by a multiple of the step between indices, the rule must be changed \cite[pp.~428--429]{B59}. A year later the same recurrence appeared in his \emph{Treatise on the Calculus of Finite Differences}, where he called the values at $m=0$ and $m=a$ arbitrary and stated no exception \cite[pp.~158--159]{B60}. He gave a count instead. There will be ``as many values of $u$ expressed in series as the equation has roots''.

The count as stated is false, and it fails for the very equation that Boole chose to illustrate it. The rule goes back to \emph{On a General Method in Analysis}, the memoir that won him a Royal Medal in 1844 \cite{RM}. There he wrote of the roots of the leading coefficient, ``For every such value $u_m$ is an arbitrary constant'' \cite[p.~277]{B44}. Section~\ref{count} shows how far it can fail and Section~\ref{example} settles Boole's example. Section~\ref{rule} gives the correct count. Section~\ref{knew} uses the manuscript of the memoir to ask how much of the difficulty Boole had seen, and Section~\ref{print} follows the count through the books and critics that came after. Comparing leaves 78--85 with the printed memoir also brings two errors into view, one in the angular integral on p.~275 and one in the factorial expansion on p.~278. Section~\ref{formulas} corrects both.

\section{How many constants are free?}\label{count}
We work over $\mathbb C$. Let $E^{-1}v(x)=v(x-1)$, and following Boole put $\rho=xE^{-1}$ and $\pi=x(1-E^{-1})$. On the factorials $e_m(x)=\fall{x}{m}=x(x-1)\cdots(x-m+1)$, with $e_0=1$, these act by $\rho e_m=e_{m+1}$ and $\pi e_m=me_m$. Substituting $u=\sum_{m\ge0}u_me_m$ in $f_0(\pi)u+f_1(\pi)\rho u+\cdots+f_s(\pi)\rho^su=0$ gives
\begin{equation}\label{row}
 f_0(m)u_m+f_1(m)u_{m-1}+\cdots+f_s(m)u_{m-s}=0\qquad(m\ge0),
\end{equation}
where $u_m=0$ for $m<0$ and the $f_j$ are polynomials with $f_0\ne0$. These operators act on the nonnegative lattice alone. The factor $x$ in $\pi$ kills the backward term at zero, and $\rho^j=\fall xj E^{-j}$ vanishes for $0\le x<j$. No question of convergence arises. At $x=0,1,2,\ldots$ the sum terminates, and because $e_m(x)=0$ for $m>x$ while $e_x(x)=x!$, the coefficients and the values at these points determine each other. Counting solutions of \eqref{row} therefore counts solutions of the difference equation on the nonnegative integers.

Boole's rule rests on the observation that $u_r$ drops out of row $r$ when $f_0(r)=0$. The remaining terms of the row must still vanish, and they may constrain a coefficient that an earlier root had seemed to leave free.

\begin{thm}\label{bounds}
Suppose that $f_0$ has $N\ge1$ distinct nonnegative integral roots. The solutions of \eqref{row} form a space of dimension $d$ with $1\le d\le N$, and the coefficient at the largest root is always free.
\end{thm}
\begin{proof}
If a solution vanishes at every root of $f_0$, the other rows give $u_m=0$ for each $m$ in succession. Evaluation at the $N$ roots is therefore injective, so $d\le N$. For the lower bound let $M$ be the largest root. Put $u_m=0$ for $m<M$ and choose $u_M$ at will. Rows $0,\ldots,M$ hold, and since $f_0(m)\ne0$ for $m>M$ each later row determines the next coefficient.
\end{proof}

When every root of $f_0$ is a nonnegative integer and the roots are distinct, Boole's count asserts $d=N$. Both bounds are attained, and the lower one is attained for every $N$.

\begin{thm}\label{family}
For each integer $k\ge0$ the equation $\fall{\pi}{k+1}u+\rho u=0$ has $k+1$ distinct nonnegative integral roots and exactly one free constant.
\end{thm}
\begin{proof}
The rows are $\fall{m}{k+1}u_m+u_{m-1}=0$, and the roots are $0,\ldots,k$. Rows $1,\ldots,k$ force $u_0,\ldots,u_{k-1}$ to vanish. By Theorem~\ref{bounds} the coefficient $u_k$ is free, and it determines the rest.
\end{proof}

The collapse can be seen without any series. Since $\fall{\pi}{k+1}=\fall{x}{k+1}(1-E^{-1})^{k+1}$, the equation of Theorem~\ref{family} for a function $v$ is
\[
 \fall{x}{k+1}(1-E^{-1})^{k+1}v(x)+x\,v(x-1)=0 .
\]
At $x=1,\ldots,k$ the first term is zero, so $v(0)=\cdots=v(k-1)=0$. Adjacent roots are not required either. If $f_0(m)=(m-a)(m-b)$ with integers $0<a<b$ and the rows are $f_0(m)u_m+u_{m-1}=0$, then row $b$ gives $u_{b-1}=0$, and working backwards gives $u_a=0$ whatever the gap.

The upper bound is attained by an equation of Boole's own. For $x(x-1)u=0$ he finds the rows $m(m-1)u_m+2(m-1)u_{m-1}+u_{m-2}=0$ \cite[p.~278]{B44}. Row~1 vanishes identically, both roots keep their constants, and $d=N=2$. The count is right here because the coefficients happen to be compatible, which the rule does not ask.

\section{Boole's example}\label{example}
The example common to the memoir and the treatise of 1860 is
\begin{equation}\label{ninenine}
 x(x-a)u_x-(2x-a-1)x\,u_{x-1}+(1-q^2)x(x-1)u_{x-2}=0,
\end{equation}
obtained from an equation of the second order on multiplying by $x$. Its factorial coefficients satisfy \eqref{rec}, and $f_0$ has the roots $0$ and $a$.

\begin{thm}\label{parity}
Let $a$ be a positive integer and $q\ne0$. Equation \eqref{rec} has one free constant when $a$ is even and two when $a$ is odd.
\end{thm}
\begin{proof}
Let $a$ be even. Row $a$ reads $q^2u_{a-2}=0$. For even $m$ with $0<m<a$, row $m$ gives $q^2u_{m-2}=m(m-a)u_m$, so the vanishing passes down to $u_0=0$. A solution is then determined by $u_a$, which is free by Theorem~\ref{bounds}. Let $a$ be odd. Rows of even index never meet the root $a$, so $u_0$ is free and determines the even coefficients. If $a>1$, row~1 gives $u_1=0$ and the odd rows below $a$ carry this to $u_{a-2}=0$. Row $a$ therefore holds with $u_a$ arbitrary.
\end{proof}

For $a=q=2$ one can test function values directly. Equation \eqref{ninenine} gives $u(1)=u(0)$ at $x=1$ and $u(1)=-3u(0)$ at $x=2$, whence $u(0)=0$. The series that Boole attaches to the first constant has the denominators $2(2-a)$ and $2\cdot4(2-a)(4-a)$, and a reader may answer that they exclude even $a$ on sight. The text does not say so. Boole himself distinguishes two questions in 1844. He accepts both series for the multiplied equation (99), but thinks that only the second solves the original equation. He attributes the first to the extra factor $x$ and questions the usual count by order \cite[p.~278]{B44}. This reservation concerns the passage back to the original equation. For positive even $a$ and $q\ne0$, the first series already fails for (99). In 1860 Boole starts from the original equation, multiplies by $x$ and includes both series in the ``complete solution'' without repeating his reservation \cite[p.~159, (b)]{B60}.

\subsection*{A second method}
The odd values belong to a second treatment of the same equation, which Boole introduced in 1860 to obtain series that terminate \cite[pp.~159--160]{B60}. He puts $u_x=\mu^xv_x$ and finds that the equation for $v$ has only two terms when $\mu=1\pm q$. For either sign this gives
\begin{equation}\label{mu}
 u_x=\mu^x\sum_m a_m\fall xm,\qquad m(m-a)a_m+\frac{\mu-1}{\mu}(2m-a-1)a_{m-1}=0,
\end{equation}
where the sum starts at $m=0$ or at $m=a$. There are now two starting points and two values of $\mu$. Boole concludes that ``either series, by giving to $\mu$ both values in succession, puts us in possession of the complete integral''. It matters here whether completeness means spanning the solution space on the nonnegative integers or supplying two independent solutions.

\begin{thm}\label{twomu}
Let $a$ be a positive integer and $q\ne0,\pm1$. Let $S_+$ and $S_-$ be the functions on the nonnegative integers given by \eqref{mu} with $\mu=1+q$ and $\mu=1-q$, starting at $m=a$ with $a_a=1$. Then
\[
 (1-q)^aS_+=(1+q)^aS_-.
\]
A series \eqref{mu} with $a_0\neq0$ exists if and only if $a$ is odd. For odd $a$ the two series that start at $m=0$ and have $a_a=0$ are linearly independent.
\end{thm}
\begin{proof}
Every series that satisfies \eqref{mu} for all $m\ge0$ solves \eqref{ninenine}. Since $S_\pm$ vanish for $x<a$, and since \eqref{ninenine} determines $u_x$ from its predecessors when $x>a$, each is fixed by its value at $x=a$. These values are $(1\pm q)^aa!$, which proves the identity.

For $0<m<a$ the relation determines $a_m$ from $a_{m-1}$, and the factor $2m-a-1$ is an odd integer when $a$ is even. If $a_0\ne0$ and $a$ is even, then $a_{a-1}\neq0$, whereas the relation at $m=a$ demands $(a-1)a_{a-1}=0$. If $a$ is odd, the factor vanishes at $m=(a+1)/2$ and the series can be stopped there. It equals $(1\pm q)^xP_\pm(x)$ with a polynomial $P_\pm\ne0$. For the forward shift $E$, the operator $E-\mu$ lowers the polynomial degree in $\mu^x P(x)$, whereas $E-\nu$ preserves it if $\nu\ne\mu$. Applying a sufficiently high power of $E-(1+q)$ to a putative dependence therefore leaves only the second term, forcing its coefficient to vanish. The first then vanishes as well.
\end{proof}

For positive even $a$ the two series from $m=a$ span the full one-dimensional space on the nonnegative integers. For positive odd $a$ they still span a line, whereas the terminating series from $m=0$ span the full two-dimensional space. Thus only the latter choice gives two independent solutions.

The sentence before Boole's claim pairs the start at $0$ with positive odd $a$ and the start at $a$ with negative odd $a$. His two exercises also specify odd parameters of opposite signs \cite[p.~178]{B60}. He may have meant each terminating series in its own case. The positive odd case he works out supports that reading. The negative odd case raises a boundary problem.

Let $a=-2k-1$, $k\ge0$ integral, and $q\ne\pm1$. Interpret a negative factorial on the nonnegative integers by $\fall x{-r}=1/[(x+1)\cdots(x+r)]$ for $r>0$. For either $\mu=1\pm q$, set $b=(\mu-1)/\mu$ and $a_a=1$. The terminating branch of \eqref{mu} is $u_x=\mu^x V(x)$, where
\[
 V(x)=\sum_{j=0}^k c_j\fall x{a+j},\qquad
 c_j=\binom kj(-2b)^j\frac{(2k-j)!}{(2k)!}.
\]
Indeed, \eqref{mu} gives $j(2k+1-j)c_j=-2b(k+1-j)c_{j-1}$ and we set all later coefficients to zero. The usual shift identities for falling factorials hold as rational identities for negative indices too. Thus after division by $\mu^x$, \eqref{ninenine} holds identically as a rational function, in particular at every integer $x\ge2$. At $x=-1$ the function $V$ has a simple pole with residue $\sum_j c_j/(2k-j)!=(1-2b)^k/(2k)!$. Taking the limit at $x=1$ and using $1-q^2=\mu(2-\mu)$ gives the residual on the grid, where the last term is omitted,
\[
 (1-a)(u_1-u_0)=-\frac{2-\mu}{(2k)!}\left(\frac{2-\mu}{\mu}\right)^k\ne0.
\]
For $a=-1$ the two values are $q-1$ and $-(1+q)$. Neither branch alone solves the grid problem. Only $u_0$ is free, since $x(x-a)\ne0$ at every positive integer. The distinction between an interior identity and a boundary row recurs in the companion paper \cite[Prop.~1]{H2}.

Returning to positive odd $a$, we find two slips in Boole's formula (k). For odd $a>1$ Boole's text attaches to the factor $(1-q)^x$ the series
\[
 1+\frac{q}{1+q}\,\frac{(1-a)x}{1\cdot(1-a)}+\frac{q^2}{(1+q)^2}\,\frac{(1-a)(3-a)x^{(2)}}{1\cdot2(1-a)(3-a)}+\cdots
\]
\cite[p.~160, (k)]{B60}. By \eqref{mu} the denominators $1+q$ should be $1-q$, and the last factor $3-a$ should be $2-a$. The first slip shows at once, because \eqref{ninenine} at $x=1$ requires $u_1=u_0$, while the printed function takes the values $1$ at $x=0$ and $1-2q^2/(1+q)$ at $x=1$.

To separate the two slips without a vanishing denominator, take $a=5$ and write $b=q/(1-q)$. Once the first denominator has been corrected throughout, the printed cancellation gives $b^2/2$ for the coefficient of $\fall x2=x(x-1)$. Row~2 instead gives $b^2/3$. The corrected polynomial is $1+bx+b^2\fall x2/3$.

\section{The corrected rule}\label{rule}
Boole's constants do exist if the rows at the roots are left aside. A finite matrix then records what those rows demand. Let $r_1<\cdots<r_N$ be the distinct nonnegative integral roots of $f_0$, with $N\ge1$.

\begin{thm}\label{correct}
For every $c\in\mathbb C^N$ there is exactly one sequence with $u_{r_i}=c_i$ for each $i$ that satisfies every row of \eqref{row} except perhaps rows $r_1,\ldots,r_N$. The left side of row $r_i$ is then $\sum_kC_{ik}c_k$, where the matrix $C$ is strictly lower triangular and depends only on the equation. Hence $d=N-\operatorname{rank}C$, and Boole's count $d=N$ holds exactly when $C=0$.
\end{thm}
\begin{proof}
At a root the value is prescribed, and at every other index the row determines $u_m$ from its predecessors. This gives existence, uniqueness and linearity in $c$. Since $f_0(r_i)=0$, the left side of row $r_i$ involves only $u_m$ with $m<r_i$, and these depend only on the $c_k$ with $r_k<r_i$. Hence $C$ is strictly lower triangular. A solution of all rows corresponds to a vector $c$ with $Cc=0$.
\end{proof}

The same argument applies to a formal series starting at $\alpha$. Write $v_k=u_{\alpha+k}$ for $k\ge0$ and put $v_k=0$ for $k<0$. Replacing $f_j(m)$ by $f_j(\alpha+k)$ gives the same triangular construction. Roots separated by a positive integer can therefore constrain one another even when neither is integral. This statement concerns coefficients alone and requires no convergence assertion for shifted factorials.

Fix $f_0$, $s\ge1$ and a nonnegative degree bound for $f_1,\ldots,f_s$. Then $d=1$ outside a proper algebraic subset of their coefficient space \cite[Thm.~3]{H2}. For $N=1$ this follows at once. Otherwise take rows $2,\ldots,N$ and columns $1,\ldots,N-1$ of $C$. The determinant is polynomial in the variable coefficients, since elimination divides only by fixed nonzero values of $f_0$. At $f_1=1$, $f_j=0$ for $j>1$, the submatrix is lower triangular with nonzero diagonal. Indeed, propagation from one root to the next multiplies by $-1/f_0(m)$ at each intervening index. Thus the determinant is not identically zero, and wherever it is nonzero the rank is $N-1$.

For two-term equations the matrix can be read off directly.

\begin{thm}\label{twoterm}
Let the rows be $f_0(m)u_m+g(m)u_{m-s}=0$ with $s\ge1$, and sort the nonnegative integral roots of $f_0$ into classes modulo $s$. Then $d$ is the number of classes that occur, plus the number of pairs $r<r'$ of consecutive roots in one class for which $g(m)=0$ at some $m\equiv r\pmod s$ with $r<m\le r'$.
\end{thm}
\begin{proof}
The rows of different classes are independent. Order the roots by class, then by size within each class. Each block of $C$ is zero off its first subdiagonal. Its entry for consecutive roots $r<r'$ is a nonzero multiple of the product of the values $g(m)$ over the indices $m$ named in the theorem. The rank is the number of nonzero entries.
\end{proof}

This contains Theorems~\ref{family} and~\ref{parity}. In \eqref{rec} the roots $0$ and $a$ share a class exactly when $a$ is even, and $g=-q^2$ never vanishes.

The extension argument of Theorem~\ref{correct} has a counterpart for functions. The coefficient of $u(x)$ in $f_0(\pi)u+\cdots+f_s(\pi)\rho^su$ is $f_0(x)$. Indeed, by induction $\pi^ku(x)$ equals $x^ku(x)$ plus terms at smaller arguments, and for $j\ge1$ the arguments in $f_j(\pi)\rho^ju(x)$ are at most $x-j$. Thus the same argument applies to the points $x=0,1,2,\ldots$ in place of the rows. Any values at the points $r_1,\ldots,r_N$ extend to exactly one function that satisfies the difference equation at every other point. For Boole's example the failure can be located and measured.

\begin{thm}\label{located}
Let $a=2h$ with $h$ a positive integer. A function $u$ with $u(0)=1$ that satisfies \eqref{ninenine} at $x=0,\ldots,a-1$ gives its left side at $x=a$ the value
\[
 \frac{(-1)^h\,(2h)!}{4^{h-1}\bigl((h-1)!\bigr)^2}\;q^{2h}
\]
whatever $u(a)$ may be. With $u(a)$ arbitrary it extends to a function that satisfies \eqref{ninenine} at every nonnegative integer except possibly $a$.
\end{thm}
\begin{proof}
Let $p=\sum_{k=0}^{h-1}c_ke_{2k}$ with $c_k=q^{2k}/\prod_{i=1}^k2i(2i-a)$, the initial part of Boole's first series, and let $L$ be the operator of \eqref{ninenine}. The terms telescope to $Lp=-q^2c_{h-1}e_a$, which vanishes at $x=0,\ldots,a-1$. By uniqueness $u=p$ there. The left side at $x=a$ does not involve $u(a)$, so it equals $Lp(a)=-q^2c_{h-1}\,a!$, and $\prod_{i=1}^{h-1}4i(i-h)=(-4)^{h-1}((h-1)!)^2$ gives the stated value. For $x>a$ the coefficient $x(x-a)$ is nonzero and determines $u(x)$.
\end{proof}

For $q\ne0$ the residual is nonzero. At $a=2$ the value is $-2q^2$ and at $a=4$ it is $6q^4$. Boole's first constant is thus excluded by the equation at the single point $x=a$. A companion paper treats the equation on all the integers, where it has three free constants for even $a>0$ and four for odd $a>0$ when $q\ne0,\pm1$, and relates its nonzero rows to the degree recurrence of Legendre functions \cite{H2}.

\section{What Boole knew}\label{knew}
Boole understood the obstruction for differential equations before the memoir was printed. Its postscript, dated 31 August 1844, amends the rule of part~B: if $f_0(D)$ contains factors $\varphi(D)$ and $\varphi(D+r)$, with $r$ a multiple of the step, the pair is to be replaced by $\{\varphi(D)\}^2$ \cite[p.~282]{B44}. Logarithms then enter, as they do in the method that Frobenius later systematised \cite{F}. The postscript names part~B alone. Part~F, on difference equations, goes unmentioned.

A sympathetic reader can still assemble the missing exception from the memoir. Part~F derives its recurrence ``precisely as in the case of differential equations'', and its second section ends by doubting that equations with equal or imaginary factors admit a theory like the one given for differential equations \cite[pp.~277--278]{B44}. Read with the postscript, which treats integrally separated factors as equal ones, the doubt would place the resonant cases outside the difference theory altogether. (The doubt was only half justified. On a sufficiently negative integer tail, under the spectral and degree hypotheses of the transfer theorem, equal, imaginary and integrally separated roots all keep their constants \cite[Thm.~4]{H2}.) On this reading the sentence on p.~277 lacks a cross-reference and nothing more.

The Royal Society catalogues the surviving manuscript as PT/28/3, with the first page missing and the postscript dated 31 August \cite{MS}. The images show where the qualification occurs. On leaf~83 the rule follows the recurrence, with a corrected equation number in the cross-reference. Leaf~84 displays both series and questions the passage from the multiplied equation to the original one. On leaf~85 a separate strip below the example carries the reservation about equal and imaginary factors. The postscript on leaves~90--91 expressly names the differential rule in part~B and illustrates it with $D(D+2)$. The placement of the strip alone cannot date the qualification or establish its intended scope.

The treatises confirm the pattern. By 1860 Boole had set out the exception in a textbook, worked an example of it, and cited the memoir in the same article \cite[pp.~429--430]{B59}. He then wrote the corresponding article for finite differences, sent the reader back to \emph{Differential Equations} for comparison, and left the exception out \cite[pp.~158--160]{B60}. The doubt Boole expressed in 1844 about equal and imaginary factors is missing too, and the count in its place covers every root. The chapter applies the rule twice more. In article~10 the rows have the form $\mu^2(am^2+bm+c)u_m+N(m)u_{m-1}=0$ with $N$ linear, and Boole attaches a constant to each root $\alpha$, $\beta$ of the quadratic \cite[p.~174]{B60}. If $\beta-\alpha$ is a positive integer, row $\beta$ and its predecessors annul the first constant unless $N$ vanishes at one of $\alpha+1,\ldots,\beta$. In article~11 the coefficient at a root of a cubic is again called ``an arbitrary constant'' without condition \cite[p.~176]{B60}. The chapter closes by comparing the two classes of equation, and finds ``a marked difference'' in their conditions of finite solution \cite[p.~177]{B60}. The closing comparison does not discuss the compatibility of the coefficient equations.

The unfinished papers edited by Todhunter supply a third differential treatment. The argument begins by excluding integral differences between distinct exponents, considers equal factors and then explicitly takes up factors separated by integers \cite[pp.~179--181]{B65}. On p.~182 Todhunter marks his own explanation of an obscure passage in the manuscript. The division into cases is already explicit on p.~181, before that intervention.

Panteki describes De Morgan's favourable reaction \cite[p.~495]{PT}. Boole's outline of 19 June 1843 discusses differential series and counts constants in a generating-function equation. Neither that outline nor De Morgan's replies address the factorial obstruction \cite[pp.~11--14, letters~2--5]{Smith}. In January 1845 Boole said he had changed the memoir almost beyond recognition \cite[p.~15, letter~7]{Smith}. We cannot tell which version of part~F De Morgan saw or infer from Kelland's support for publication and an award \cite{UCC} what prompted the postscript. In June 1860 De Morgan praised the sequel to the differential treatise and commented on pp.~19--20, leaving the count on pp.~158--160 unmentioned \cite[p.~78, letter~63]{Smith}.

The comparison at the end of article~5 deserves particular attention. Boole directs the reader to p.~454 of \emph{Differential Equations} \cite[p.~160]{B60}. There he reserves an exceptional case, and on the next page he explains that an odd integral parameter introduces a logarithm \cite[pp.~454--455]{B59}. Denote that parameter by $b$. The exponents are $0$ and $1-b$, so the identification $a=1-b$ takes every positive even $a$ of Theorem~\ref{parity} to a negative odd $b$. A reader following the reference could therefore have recognised the exceptional spacing. Whether Boole intended the comparison to qualify his count or only to illuminate the terminating series he had just discussed is unclear. As printed, the factorial rule gives no condition on the earlier coefficients at a later root. In the example that condition excludes the first constant when $a$ is positive and even and $q\ne0$.

Boole sought to maintain an unbroken analogy between operational methods \cite[p.~232]{B44}. In this example the symbols carried the recurrence and its proposed count from one calculus to the other. The condition on the earlier coefficients, which follows from the very same recurrence, remained implicit at best.

\section{The count in print}\label{print}
Panteki's account of the memoir \cite{PT,P} brings the two methods close together. In stage~3 she illustrates the differential method with two series starting at $0$ and $a$ \cite[p.~290, (45.29)--(45.32)]{PT}. Before division, the coefficient equation underlying (45.31) reads
\[
 m(m-a)u_m=n^2u_{m-2}.
\]
At $a=2$ the row $m=2$ gives $0=n^2u_0$. For $n\ne0$ the first series therefore loses its free constant. This is a restriction on the two power series, not on the dimension of the differential equation's full solution space. In stage~8 Panteki explicitly relates the difference method of part~F to stage~3 \cite[p.~294, (45.60)--(45.62)]{PT}. She does not draw the conclusion above in these passages or identify the discrepancy between the two treatises.

The exception was easy to lose even where Boole had supplied it. In a memoir of 1850 on the same subject, C.~J. Hargreave, who took most of his examples from Boole's paper, solved the general linear differential equation with rational coefficients by one series for each root of $f_0$, every series having its own constant \cite[arts.~11, 18]{H}. He made an exception of equal roots alone \cite[art.~12]{H}. Then, in an example with two positive integral roots, he found that one of the series ``gives no result, the coefficients becoming infinite'' \cite[art.~15]{H}. He supplied the missing solution by another method and let the general statement stand.

Boole's work on factorials found readers. In 1855 Robert Carmichael credited the memoir with the rule for operating on them, and solved equations of the form $F(x\Delta)u_x=0$ with one constant for each root, the roots being ``all real and unequal'' and ``supposed integers'' \cite[pp.~149--150]{C}. With a single term the count is right, and he went no further.

The postscript did not expressly address difference equations, and the count of 1860 travelled with the book. C.~H. Schnuse's German version of 1867 renders it faithfully: there are ``soviele Werthe von $u$ in Reihenform, als diese letzte Gleichung Wurzeln hat'' \cite[p.~171]{Sch}. J.~F. Moulton, who edited the second and third editions after Boole's death, kept both the count and the example \cite[p.~243]{B72}, \cite[pp.~243--244]{B80}. A fourth edition, published in New York in 1958 with little changed but the notation, prints them again \cite[p.~243]{B58}.

The two errors in formula~(k) recur in the German translation \cite[p.~173]{Sch} and in the three later English printings \cite[p.~245]{B72}, \cite[p.~245]{B80}, \cite[p.~245]{B58}. The reprints document the transmission of the formula. They cannot show whether individual readers noticed the errors.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Year & Text & Equations & Integrally separated roots\\
\midrule
1844 & Memoir, part B and postscript & differential & exception stated (p.~282)\\
1844 & Memoir, part F & difference & no exception stated (p.~277)\\
1850 & Hargreave & differential & met in one example (art.~15)\\
1855 & Carmichael & difference, one term & no conflict arises (p.~150)\\
1859 & \emph{Differential Equations} & differential & exception stated (p.~429)\\
1860 & \emph{Finite Differences} & difference & no exception stated (p.~158)\\
1865 & Boole's posthumous papers & differential & exception in the proof (pp.~179--182)\\
1867 & German version by Schnuse & difference & no exception stated (p.~171)\\
1872, 1880 & Editions by Moulton & difference & no exception stated (p.~243)\\
1933 & Milne-Thomson & difference & exceptional case solved (pp.~451--457)\\
1958 & Reissue of Moulton's text & difference & no exception stated (p.~243)\\
\bottomrule
\end{tabular}
\medskip
\caption{The rule and its exception.}
\end{table}

Later specialists saw that Boole's series were unfinished, and located the fault elsewhere. In 1891 W.~Heymann remarked that the series in the treatise, having missed the connection with the hypergeometric normal forms, remained in need of discussion \cite[p.~320]{Hey}. In 1911 G.~Wallenberg credited Boole with the first series for equations of the second order and complained that the main thing, the proof of convergence, was almost always missing \cite[p.~V]{WG}. Neither passage observes that some of the series do not exist.

The term \emph{factorial series} also has a different meaning in this literature. N\"orlund opens his chapter on the subject with terms proportional to $s!/[x(x+1)\cdots(x+s)]$ \cite[p.~256, (1)]{N}. Boole's $e_m$ are polynomials. N\"orlund also treats equations whose coefficients admit factorial expansions \cite[pp.~353--378]{N}. Here the expansion is of the solution itself.

The gap was filled within Boole's own calculus. L.~M. Milne-Thomson, whose article of 1932 cites the edition of 1872 and blames the narrow scope of the method on Boole's restricted definition of the operators \cite[p.~311]{MT32}, generalised $\pi$ and $\rho$. He gave a section of his treatise of 1933 to the ``Exceptional Cases'' in which roots coincide or differ by an integer, and obtained the missing solutions by differentiating with respect to the root \cite[\S14.22]{MT}. We found no remark there on Boole's count. Those further solutions lie outside the series \eqref{row}, which are the ones that Boole was counting, so they do not rescue his sentence.

In 2022 Cheng, Chiang and Ching returned to what they described as a largely forgotten memoir \cite[p.~64]{CCC}. They explained how Boole used the same formal calculus to obtain series solutions of differential and difference equations. Their discussion does not address the number of independent constants in those series.

\section{Two formulas in the memoir}\label{formulas}
\subsection*{A missing power of $t$}
For real $r,t$ and positive odd $n=2k+1$ write
\[
 J_n(f)=\int_0^\pi\sin^n x\, f(r+t\cos x)\,dx ,\qquad D=t\,\partial_t .
\]
In item~3 of the footnote to equation (92), Boole gives the value of $J_n(f)$ as
\[
 B_k(G)=2^k k!\prod_{j=1}^k\bigl(D-(2j-1)\bigr)\,[G(r+t)-G(r-t)],
\]
where the bracket stands for his $(d/dr)^{-n}\{f(r+t)-f(r-t)\}$ \cite[p.~275]{B44}. We take $G$ to be one $n$th primitive of $f$, used at both endpoints. Boole does the same in item~2, where a single triple integral is evaluated at $r+t$ and $r-t$.

\begin{thm}\label{power}
If $G$ has $n$ continuous derivatives on $\mathbb R$ and $G^{(n)}=f$, then $B_k(G)=t^nJ_n(f)$.
\end{thm}
\begin{proof}
The fundamental theorem applied to $-G(r+t\cos x)$ gives the case $n=1$. Suppose the result holds at $n$. Given $G\in C^{n+2}(\mathbb R)$ with $G^{(n+2)}=f$, set $h=G^{(n)}\in C^2(\mathbb R)$. Differentiation under the integral sign, justified by the boundedness of the derivative of the integrand on compact sets, and integration by parts give
\begin{equation}\label{step}
 (n+1)\partial_tJ_n(h)=(n+1)\int_0^\pi\sin^n x\cos x\,h'(r+t\cos x)\,dx=tJ_{n+2}(h'').
\end{equation}
Since $B_{k+1}=(n+1)(D-n)B_k$ and $(D-n)(t^nJ_n(h))=t^{n+1}\partial_tJ_n(h)$, the result follows at $n+2$.
\end{proof}

The printed expression is $t^n$ times the integral. For $t\ne0$ divide by $t^n$. At zero use $J_n(f)=f(r)\int_0^\pi\sin^n x\,dx$. The choice $t=1$ conceals the error. With $n=3$, $f=1$ and $G(s)=s^3/6$ it gives $B_1=4t^3/3$. At $r=0$, $t=2$ this is $32/3$, whereas the integral is $4/3$.

Boole's text suggests where the factor went. Since $D(D+n)=t^2\partial_t^2+(n+1)t\partial_t$, for $f$ with two continuous derivatives \eqref{step} and the identity $\partial_t^2J_n(f)=J_n(f'')-J_{n+2}(f'')$ give
\[
 D(D+n)J_n=t^2\partial_r^2J_n,\qquad\text{and hence}\qquad D(D-n)(t^nJ_n)=t^2\partial_r^2(t^nJ_n).
\]
The integral obeys the first equation and the printed expression the second. In Example~2 Boole solves an equation of the first kind for an integral scaled in the same way, and his solution carries the factor $1/t^n$ \cite[p.~273]{B44}. Item~1 of the footnote passes to the unscaled integral, whose equation has $D(D-n)$, and the factor properly disappears. Item~2 then prints $D(D+n)$ where item~1 requires $D(D-n)$. The two normalisations are confused on the page where item~3 returns to a scaled integral and omits the factor that it needs.

On leaf~78 of the manuscript the operator has the prefactor $1/t^n$. On leaf~80 the calculation following (92) concerns the attraction of a sphere. The printed footnote is absent there \cite{MS}. These observations do not establish when the omission arose.

A looser reading of $(d/dr)^{-n}$ does not save the formula. If one takes an arbitrary primitive of the \emph{difference} $f(r+t)-f(r-t)$, then for $n=3$ the bracket may change by $\alpha(t)r^2+\beta(t)r+\gamma(t)$, and $B_1$ changes by at most a quadratic in $r$ when $\alpha,\beta,\gamma$ are differentiable. For $f(s)=s^3$ and $G(s)=s^6/120$ one finds at $t=2$ that
\[
 B_1(G)=\tfrac{32}{3}r^3+\tfrac{128}{5}r=8J_3(f),
\]
so the required change is the cubic $-\tfrac78B_1(G)$.

\subsection*{A sign}
For $x(x-1)u_x=0$ Boole prints the correct general recurrence, quoted after Theorem~\ref{family}, and the correct conclusion that the solution vanishes at every integer $x\ge2$. One coefficient in the expansion between them is wrong. With $u_0=a_0$ and $u_1=a_1$ as the free coefficients, rows 2 and 3 give $u_2=-(2a_1+a_0)/2$ and
\[
 u_3=\frac{3a_1+2a_0}{6},\qquad\text{where the memoir has}\qquad \frac{3a_1-2a_0}{6}
\]
\cite[p.~278]{B44}. At $x=3$ all later terms vanish and the printed series equals $-4a_0$, so that for $a_0=1$ the left side of the equation is $3(3-1)(-4)=-24$. The slip affects nothing else. The numerator on manuscript leaf~85 already reads $3a_1-2a_0$ \cite{MS}.

\section{Precedents and verification}
Resonance between integrally separated roots is standard, and we claim no priority for it or for the integral identity. For equations of the first order Abramov and Petkov\v{s}ek reduce the dimension of the solution space on the integers to the kernel of a finite two-diagonal matrix and show that every dimension occurs \cite{AP}. Theorem~\ref{correct} applies the same elementary idea to Boole's recurrence of any length. We have not found Theorems~\ref{correct}--\ref{located} stated for Boole's equations, though our search was limited. In a different factorial expansion Laporta checks explicitly that the remaining terms vanish at such roots \cite[arXiv version, after (49)]{L}, which is the condition that Boole's rule omits.

We searched Panteki's 1991 thesis \cite{PT} and screened all 90 numbered items in Smith's edition of the correspondence \cite{Smith}, checking relevant passages in context. Neither there nor in the other sources examined have we found an earlier notice of the discrepancy between the qualifications attached to the two counts in 1859 and 1860, or an earlier correction of either formula in Section~\ref{formulas}. We have also found no published correction of formula~(k) in the works examined. Digitised text can obscure mathematical notation, and we have not collated Smith's text with the manuscripts \cite{UCL}. We could consult only the extract and references of \cite{MT32}, the abstract and references of \cite{P} and the contents and chapter previews of \cite{N}. This search does not establish priority.

For Theorem~\ref{twomu}, \texttt{SecondMethod.lean} checks the even obstruction, constructs the terminating coefficients for odd $a$, proves proportionality from the grid equations and initial data, and checks separation for sequences annihilated by powers of the respective shift operators. It also checks the two denominator calculations. The passage from polynomials to finite differences and the substitution giving \eqref{mu} are paper arguments. The script \texttt{second\_method.py} tests $1\le a\le9$ for three choices of $q$. The proof for negative odd $a$ is given on paper and has not been formalised in Lean. The script \texttt{negative.py} checks the boundary residual and rows $2$ through $9$ for $a=-1,-3,\ldots,-51$, four values of $q$ and both signs.

The Lean 4.28.0 archive includes \texttt{Rank.lean}, which treats abstract triangular recurrences over any field. The dimension formula assumes finitely many zero indices of the diagonal sequence. For a polynomial evaluated at integers this finiteness can fail in characteristic $p>0$, since a zero then recurs every $p$ steps. In \texttt{Chains.lean} we verify propagation between successive roots, the dimension of the surviving coordinate space and the factorial product. For Theorem~\ref{located}, \texttt{PolynomialRows.lean} applies the difference operator to the finite sum and proves the residual for every function satisfying the earlier rows over a field of characteristic zero. \texttt{Extension.lean} proves unique extension from the two root values. \texttt{Survivors.lean} proves the dimension count for arbitrary step size by counting roots from which no later root is reachable along nonzero couplings. The residue-class description of that count and the general passage to coefficient rows are given in the text. \texttt{Counting.lean} checks the rational parity cases and \texttt{Audit.lean} checks the angular theorem, its cubic tests and the sign calculation. The first differential equation in expanded form is checked in \texttt{Audit.lean} and its change of scale in \texttt{Scale.lean}. Finally \texttt{Euler.lean} proves both Euler equations for the integral. These checks do not cover the historical conclusions. Exact elimination tests cover 400 triangular and 400 two-term systems. A separate symbolic computation checks the residual for every even $a$ from 2 through 20. \leanarchive

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}